\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,hmargin=1in,vmargin=0.84in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The largest board of order 4k+1 dominated by 2k+1 queens},pdfauthor={Jason Davies}}
\newtheorem{theorem}{Theorem}
\newcommand{\file}[1]{\nolinkurl{#1}}
\newcommand{\repository}{\href{https://github.com/jasondavies/queen-domination/tree/a6a85636495332f0293de2d20e48f53372d484f4}{\texttt{jasondavies/queen-domination} (revision \texttt{a6a856364953})}}
\definecolor{lowhigh}{HTML}{225395}
\definecolor{highlow}{HTML}{007568}
\definecolor{middle}{HTML}{B14D0D}
\definecolor{fixed}{HTML}{942048}
\definecolor{rulegrey}{HTML}{BEC9D0}
\newcommand{\shortdisplays}{%
  \setlength{\abovedisplayskip}{6pt}
  \setlength{\belowdisplayskip}{6pt}
  \setlength{\abovedisplayshortskip}{3pt}
  \setlength{\belowdisplayshortskip}{4pt}}

\def\SignedRows{
454,-445,-99,-467,111,471,-113,-473,-119,-457,129,138,157,106,-472,485,
-446,-479,476,-439,-147,-108,468,-118,-474,130,-67,-451,478,469,456,-453,
-450,463,-466,-116,109,154,-121,449,-91,126,-151,-477,-145,-88,470,-150,
-153,-62,-460,148,-452,-455,-448,-140,65,-461,-51,-152,-127,459,464,120,
458,465,462,98,107,102,131,142,149,-104,137,-132,105,-92,-139,-144,
123,136,-103,-146,-95,-156,155,-94,141,42,-115,70,117,-110,-143,78,
-75,-134,89,-128,-135,-64,-5,-72,-79,100,73,82,125,122,97,22,
133,-26,-39,112,37,68,41,-124,-43,76,1,24,27,-36,-83,14,
-71,90,-85,-114,45,-80,61,-84,101,56,-9,96,3,-4,-15,-30,
81,-10,11,-74,-77,-431,93,-40,87,-86,69,435,7,-433,434,427,
-418,-415,416,-419,-404,411,408,-405,388,46,-430,-423,-394,429,-390,-58,
-386,-425,498,509,-424,-369,504,507,566,569,576,-579,536,-559,578,557,
584,565,550,-577,510,583,544,-543,534,-581,580,-517,548,573,586,-533,
558,-575,-490,-513,582,-521,502,-501,556,571,512,-567,516,-585,500,-523,
514,-519,564,-531,492,511,530,483,574,-301,334,-563,572,549,440,309,
444,295,290,-447,-398,297,538,303,376,-371,560,-367,568,421,-570,289,
442,-397,438,279,422,349,432,-407,288,-347,-414,551,412,-547,542,395,
-282,-285,-272,353,342,-383,-348,343,326,377,332,-355,250,-413,330,-249,
-268,-327,-378,417,524,-337,-238,-329,-344,-325,-540,-239,528,-243,-240,-333,
-256,299,234,-537,-232,-541,236,323,518,339,532,-233,338,-525,562,-385,
320,-527,-230,-283,508,-539,324,-345,298,-317,316,-313,328,-281,322,-321,
296,-315,-340,273,304,-287,-292,211,318,275,506,291,-260,-487,-346,503,
-280,-352,552,358,522,493,480,555,270,561,274,553,546,-529,554,545,
488,-535,520,-277,526,-499,486,-505,-494,495,286,-271,496,441,484,491,
178,515,172,-489,-276,177,170,181,308,171,-420,-179,252,173,244,497,
208,-169,482,267,264,-481,436,-259,426,-253,-176,-443,300,475,168,-261,
-242,255,182,161,-254,-263,162,175,278,-159,-166,437,-160,165,158,-167,
164,-163,-428,-391,-174,-257,266,-269,-262,-265,28,-409,-32,35,6,-13,
410,29,18,33,-2,-59,20,-19,-16,55,52,23,48,57,-66,-53,
38,49,-60,-63,-54,-25,-44,21,-34,31,-50,-17,-354,47,-12,-231,
-8,-403,-384,-399,402,-335,406,-381,380,351,-356,-401,-382,389,-364,-393,
-400,-215,396,-183,370,-229,-184,-331,188,-373,-312,-185,-180,-219,-392,-207,
216,-225,-314,-221,210,-293,214,-379,190,-311,196,-203,222,-189,336,-195,
228,-361,374,-387,294,-307,302,-375,366,-251,310,305,284,-319,258,-209,
-248,-187,372,-365,-360,-357,-306,-199,-368,-363,-246,-359,-206,-247,350,-341,
-362,-217,202,-197,-192,-205,204,-227,-186,245,-194,-241,-218,-235,200,-201,
226,-191,220,-223,224,-193,-198,-213,212,-237
}
\ExplSyntaxOn
\cs_new_protected:Npn \PrintRows {
  \group_begin:
  \ttfamily\fontsize{9}{10.85}\selectfont
  \parindent=0pt \parskip=0pt
  \int_zero:N \l_tmpa_int
  \exp_args:No \clist_map_inline:nn {\SignedRows} {
    \int_incr:N \l_tmpa_int
    \int_compare:nNnT {\int_mod:nn {\l_tmpa_int}{16}} = {1} {
      \par\noindent
      \makebox[23pt][r]{\color{lowhigh}\bfseries\int_use:N\l_tmpa_int}
      \hspace{6pt}{\color{rulegrey}\vrule}
    }
    \makebox[26.8pt][r]{##1}
  }
  \par\group_end:
}
\ExplSyntaxOff

\title{The largest board of order $4k+1$ dominated by $2k+1$ queens}
\author{Jason Davies}
\date{4 January 2027}

\begin{document}
\maketitle
\begin{abstract}
We give an independent dominating set of 1,173 queens on the $2345\times2345$
board. Together with Bobrov's exclusion of every larger order of the form
$4k+1$, this determines the last such order at which $(n+1)/2$ queens suffice.
The construction splits a matching problem into three independent parts by
prescribing the coordinate magnitudes in each part. The certificate consists
of 586 signed integers.
\end{abstract}

\section{The endpoint}
Two squares of $Q_n$ are adjacent if they share a row, column or diagonal. A
dominating set covers each square by occupation or adjacency. Write $\gamma(Q_n)$
for its minimum size and $i(Q_n)$ for the minimum when the queens must also be
pairwise nonattacking.

\begin{theorem}\label{thm:main}
We have $\gamma(Q_{2345})=i(Q_{2345})=1173$. Consequently,
\[
\max\{4k+1:\gamma(Q_{4k+1})=2k+1\}
=\max\{4k+1:i(Q_{4k+1})=2k+1\}=2345 .
\]
\end{theorem}

Bobrov~\cite[Theorem~1]{B} proved $\gamma(Q_{4k+1})>2k+1$ for $4k+1>2345$
and reported 2033 as the largest known order attaining the bound. It therefore
suffices to attain it at $k=586$. There is no monotonicity assumption about the
smaller orders. Over \emph{all} orders, Dubiel~\cite{D} proved that 3952 is the
last at which $\lfloor n/2\rfloor+1$ queens suffice.

\paragraph{Lower bound.}
Here is a short proof of the known bound $\gamma(Q_{4k+1})\ge 2k+1$.
Suppose $2k$ queens suffice, adding queens if necessary. Choose $2k+1$
empty columns $A$ and $2k+1$ empty rows $B$. Every point of $A\times B$
must be covered diagonally. Thus the integer polynomial
\[
 P(X,Y)=\prod_{(a,b)\,\text{occupied}} (Y-X-b+a)(X+Y-a-b)
\]
vanishes on $A\times B$. Its leading homogeneous part is $(Y^2-X^2)^{2k}$,
so the coefficient of $X^{2k}Y^{2k}$ is $(-1)^k\binom{2k}{k}\ne0$.
This contradicts the Combinatorial Nullstellensatz~\cite[Theorem~1.2]{A}
over the rationals.

\paragraph{Coordinates.}
Number both axes from 0 to 2344. For a reduced point $(x,y)$ place a queen
in column $1172+2x$ and row $1172+2y$. We use $(0,0)$ and the opposite pairs
$\pm(x,h_x)$ for $1\le x\le586$. Section~\ref{sec:certificate} gives the
integers $h_x$ and completes the proof. Sections~\ref{sec:split}
and~\ref{sec:search} describe how to find them.

\newpage
\shortdisplays\section{A certificate for the upper bound}\label{sec:certificate}
The left column gives the first index $x$ on each line of consecutive signed rows $h_x$.

\smallskip
\hrule\smallskip
\PrintRows
\smallskip\hrule
\medskip

One positive label per opposite pair gives 586 per family. Reserve difference
706 and sum 714~\cite{BC}. For both families take the first $j$ positive evens
and first $585-j$ positive odds as $R_j$. If $|h_x|$ permutes $1,\ldots,586$,
summing $(h_x-x)^2+(h_x+x)^2=2(x^2+h_x^2)$ gives
\[
 2\sum\nolimits_{r\in R_j}r^2+706^2+714^2=4\sum\nolimits_{x=1}^{586}x^2
 \quad\Longleftrightarrow\quad (j-123)(2j-923)=0 .
\]
Thus $j=123$ and $R=R_{123}=\{2,4,\ldots,246\}\cup\{1,3,\ldots,923\}$.
Direct sorting gives
\[
 \{|h_x|\}=\{1,\ldots,586\},\quad
 \{|h_x-x|\}=R\cup\{706\},\quad
 \{|h_x+x|\}=R\cup\{714\}.
\]
Each set has 586 elements. Opposite points supply both signs and the centre
supplies zero. Thus the queens are independent and occupy every even row
and column.

For a remaining square $(X,Y)$ both coordinates are odd. Its reduced labels
$d=(Y-X)/2$ and $s=(X+Y-2344)/2$ are integers of opposite parity, since
$s-d=X-1172$. They satisfy
\[
 |d|+|s|=\max\{|X-1172|,|Y-1172|\}\le1171 .
\]
If both diagonals were absent, the first missing even and odd labels would give
$|d|+|s|\ge(2j+2)+(2(585-j)+1)=248+925=1173$. This contradiction proves
Theorem~\ref{thm:main}.\hfill$\square$

\newpage
\section{Three independent matching problems}\label{sec:split}
Following Bobrov~\cite{BC}, match positive absolute differences $d$ to
positive absolute sums $s$ of the same parity. Each pair gives an edge
$\{a,b\}$ with $a=(d+s)/2$, $b=|d-s|/2$. Require $1\le b<a\le586$ and each
magnitude in $T=\{1,\ldots,586\}$ exactly twice. The resulting multigraph
is a union of cycles. Orient each cycle. For $x\to y$ set $h_x=y$ if $s>d$
and $h_x=-y$ otherwise. Each magnitude occurs once as a tail and once as a
head. The labels follow from $a+b=\max(d,s)$ and $a-b=\min(d,s)$.

\paragraph{Splitting the labels.}
Fix $(d,s)=(706,2),(2,714)$, using $352,354,356,358$ once each. Partition
the other labels into
\[
 L=\{1,3,\ldots,391\},\quad B=\{393,395,\ldots,531\},\quad
 H=\{533,535,\ldots,923\},\quad E=\{4,6,\ldots,246\}.
\]
Use 196 pairs from $L\times H$, another 196 from $H\times L$ and 192 from
$(B\times B)\cup(E\times E)$. The key is to specify the multiplicity of
\emph{every} magnitude in each part before choosing any of these pairs.

\paragraph{Allocating magnitudes.}
In parts $i=1,2$ use each member of $M_i=T\setminus(S_i\cup G_i\cup P_i)$ once.
Start with $S=\{1,\ldots,157\}$ and $G=\{445,\ldots,479\}$. An arrow
in the table replaces the entries on its left by those on its right.
\begin{center}
\begin{tabular}{cccc}
\toprule
$i$ & $S\to S_i$ & $G\to G_i$ & $P_i$ \\
\midrule
1 & $156\to176$ & $\{449,475\}\to\{443,481\}$ & $\{354,356\}$ \\
2 & $150\to170$ & $\{447,477\}\to\{439,485\}$ & $\{352,358\}$ \\
\bottomrule
\end{tabular}
\end{center}
The third part uses the multiset $S_1\uplus S_2\uplus G_1\uplus G_2$.
The two fixed pairs account for $P_1\uplus P_2$. Thus every magnitude has
total multiplicity two, regardless of which three matchings are found.

\paragraph{Why 196?}
For $u\in L$, $v\in H$, we have $a+b=v$ and $2(a^2+b^2)=u^2+v^2$. Hence
\[
 \sum_{m\in M_i}m=\sum_{v\in H}v=142688,\qquad
 \sum_{m\in M_i}m^2=\tfrac12\sum_{v\in L\cup H}v^2=58212980 .
\]
To choose the size $r$ of $L$ and $H$, consider the $r$ smallest and $r$
largest odd labels. The fractional weights suggested reserving small magnitudes
and a band near 462. The remaining $462-2r$ odd pairs each need one large
magnitude. Reserve $231-r$ of mean 462 per part and the first $353-r$
small magnitudes. Before corrections the excess over the required first sum is
\[
 F(r)=\sum_{m\in T}m-710-462(231-r)-\sum_{m=1}^{353-r}m-r(924-r)
     =\tfrac12(r^2-217r+4156).
\]
Since $a\le(923+2r-1)/2=461+r$, reaching 586 requires $r\ge125$.
On this range $F$ increases. Its values at 195, 196 and 197 are
$-67$, 20 and 108, so $r=196$ minimises $|F|$. The table removes the
excess 20 and the respective second-moment excesses 7024 and 7008.
Each $M_i$ has 196 magnitudes of each parity, as required since $a+b$ is odd.

\paragraph{Multiplicity.}
For the certificate the permutation $x\mapsto |h_x|$ has ten cycles of
length 2, four of length 4, two each of lengths 8 and 11, and one each of
lengths 25, 54, 65, 70, 97 and 201. Each of the 24 cycles may be reversed
independently. This changes a successor in any longer cycle. In a two-cycle
the two parallel edges have labels $(d,s)$ and $(s,d)$, so reversing it
changes both row signs. This gives $2^{24}$ distinct placements on the
labelled board, all with the same occupied lines.

\newpage
\section{Finding the matchings}\label{sec:search}
\begin{center}
\begin{tikzpicture}[font=\footnotesize]
  \begin{scope}[x=0.176pt,y=0.176pt]
    \fill[lowhigh!7] (0,532) rectangle (392,924);
    \fill[highlow!7] (532,0) rectangle (924,392);
    \fill[middle!9] (392,392) rectangle (532,532);
    \fill[middle!9] (0,0) rectangle (246,246);
    \draw[rulegrey] (0,0) rectangle (924,924);
    \foreach \tick in {0,392,532,924}{
      \draw[rulegrey] (\tick,0) -- ++(0,-12) node[below,black] {\tick};
      \draw[rulegrey] (0,\tick) -- ++(-12,0) node[left,black] {\tick};
    }
    \node[below=12pt] at (462,0) {Absolute difference $d$};
    \node[rotate=90,above=23pt] at (0,462) {Absolute sum $s$};
  \end{scope}
  \begin{scope}[xshift=231pt,x=0.1387pt,y=0.1387pt]
    \draw[rulegrey] (0,0) rectangle (1172,1172);
    \draw[rulegrey!55] (0,586) -- (1172,586) (586,0) -- (586,1172);
    \foreach \tick in {0,586,1172}{
      \draw[rulegrey] (\tick,0) -- ++(0,-15) node[below,black] {\the\numexpr2*\tick\relax};
      \draw[rulegrey] (0,\tick) -- ++(-15,0) node[left,black] {\the\numexpr2*\tick\relax};
    }
    \node[below=12pt] at (586,0) {Column};
    \node[rotate=90,above=28pt] at (0,586) {Row};
    \fill (586,586) circle[radius=.85pt];
  \end{scope}
  \foreach \h [count=\xx] in \SignedRows {
    \pgfmathtruncatemacro{\dd}{abs(\xx-(\h))}
    \pgfmathtruncatemacro{\ss}{abs(\xx+(\h))}
    \def\ink{middle}\def\rad{.66pt}
    \ifodd\dd
      \ifnum\dd<393 \def\ink{lowhigh}\fi
      \ifnum\dd>531 \def\ink{highlow}\fi
    \else
      \ifnum\dd=706 \def\ink{fixed}\def\rad{1.45pt}\fi
      \ifnum\ss=714 \def\ink{fixed}\def\rad{1.45pt}\fi
    \fi
    \fill[\ink,x=0.176pt,y=0.176pt] (\dd,\ss) circle[radius=\rad];
    \fill[\ink,xshift=231pt,x=0.1387pt,y=0.1387pt]
       ({586+\xx},{586+(\h)}) circle[radius=\rad]
       ({586-\xx},{586-(\h)}) circle[radius=\rad];
  }
\end{tikzpicture}

\small
The 586 pairs (left) and 1173 queens (right).
\textcolor{lowhigh}{Blue} and \textcolor{highlow}{green} mark the two
196-pair matchings, \textcolor{middle}{orange} the last 192 pairs
and \textcolor{fixed}{red} the two fixed pairs.
\end{center}

\noindent
Each of the first two parts has 784 items and 26\,480 edges $e=(u,v,a,b)$.
With $A$ the item--edge incidence matrix, \file{ocenka2} fits weights $0\le p_e\le 1$
by numerically maximising
\[
 \sum_e \mathcal H(p_e)-5\cdot10^5\|Ap-\mathbf1\|_2^2,\qquad
 H(t)=-t\log t-(1-t)\log(1-t).
\]
The penalty targets one edge per item. We use the printed weights to three significant figures.

Near the end, every partner of a label may need an already used magnitude.
We defer small $u$, labels $v$ near $2c$ and magnitudes near $c$.
This keeps both $(v\pm u)/2$ near $c$, increasing the chance that both
are still available. With $r$ pairs left put
$w=\max(14,\min(70,r))$. An item with $t$ available edges has priority
\[
 -\log t-\lambda\min(1,(r-1)/20)\exp(-z^2/w^2),
\]
where $z=u/2$, $v-2c$ or $m-c$ for a low label, high label or magnitude $m$.
Backtrack if $t=0$. Choose an item of highest priority and try its edges in
decreasing order of total priority plus $0.4\log p_e$ and uniform noise in $[0,1)$.

The two runs used $(c,\lambda)=(320,6),(319,4.7)$, restarting after 15 and 80
dead ends respectively. Bobrov's unmodified \file{dostroyka} completed the last
192 pairs on the CPU. With $c=320$, seeds 100--109 and at most 5000 starts
of 40 dead ends per seed, $\lambda=5$ solved the two parts for 7 and 6 seeds
against 0 and 0 for $\lambda=0$ (GCC 13.3, \texttt{-O3}). Counts depend on
floating-point evaluation and concern only these two instances.

\smallskip
\noindent\textbf{Verification and disclosure.}
In \repository, Python checks every square and Lean combines the witness with
Bobrov's bound. OpenAI Codex assisted with the construction, programs, proofs
and writing under the author's direction.


\begingroup
\small
\begin{thebibliography}{9}
\setlength{\itemsep}{1pt}
\bibitem{A} N.~Alon, \href{https://doi.org/10.1017/S0963548398003411}{Combinatorial Nullstellensatz},
\emph{Combin. Probab. Comput.} \textbf{8} (1999), 7--29.
\bibitem{B} A.~Bobrov, \emph{Queen domination on boards of side $4k+1$:
$(n+1)/2$ queens do not suffice for $n>2345$} (2027).
\href{https://hexagonmath.org/2701.03003v1}{Hexagon 2701.03003v1}.
\bibitem{BC} A.~Bobrov, \href{https://github.com/AndreyBobrov/queens-cover/tree/2ae2a1f7fd45583627824f7795a78d3333b2d5d8}{\texttt{AndreyBobrov/queens-cover}},
revision \texttt{2ae2a1f7fd45}.
\href{https://github.com/AndreyBobrov/queens-cover/blob/2ae2a1f7fd45583627824f7795a78d3333b2d5d8/docs/method.en.md}{Method},
\href{https://github.com/AndreyBobrov/queens-cover/blob/2ae2a1f7fd45583627824f7795a78d3333b2d5d8/docs/itogi.md\#L550}{search log}
and \href{https://github.com/AndreyBobrov/queens-cover/blob/2ae2a1f7fd45583627824f7795a78d3333b2d5d8/lean/Solution.lean}{Lean proof}.
\bibitem{D} S.~Dubiel, \emph{A sharp threshold for queen domination on
square boards} (2027). \href{https://hexagonmath.org/2701.01971v1}{Hexagon 2701.01971v1}.
\end{thebibliography}
\endgroup
\end{document}